\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.02in,vmargin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Both spectral branches of quantum backflow on a finite momentum band},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hs}{\mathrm{HS}}

\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[2]
\title{Both spectral branches of quantum backflow\\on a finite momentum band}
\author{Mark Gladden -- Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The ordinary quantum backflow operator has infinitely many eigenvalues of either sign on every nondegenerate bounded band of positive momenta. We determine the rate at which each branch converges to zero. If the magnitudes on each branch are listed in decreasing order, then the logarithm of the \(n\)th eigenvalue magnitude is \(-2n\log n+O_I(n)\) on every fixed band \(I\), including bands whose closure contains zero. A common time-polynomial projection bounds both signed tails. For the matching lower bounds, we extract a definite block of kernel coefficients by moment-dual polynomials supported on the original band. The deficit in the maximal additive backflow of \(N\) spin-polarized fermions obeys the same logarithmic law. In particular, approximating the limiting band capacity to absolute error \(\varepsilon\) requires asymptotically \(\log(1/\varepsilon)/(2\log\log(1/\varepsilon))\) occupied modes.
\end{abstract}

\section{A rate for each sign}
Consider particles whose momenta lie between one and two in the dimensionless units used below. There exist positive-momentum wave functions in this interval for which, over one observation window, the probability of being to the \emph{left} of a fixed point increases. This is quantum backflow \cite{BM}. There are in fact arbitrarily many linearly independent modes on which the backflow form is positive definite, even when this interval is replaced by a much narrower one \cite[Prop.~1]{capacity}. That proposition proves existence on both branches. The paper refers to a companion findings note for fixed-band asymptotics; here we give a self-contained proof of the two signed decay rates. For a cloud of identical spin-polarized fermions the ability to occupy another distinct positive mode yields a further increase in the additive expected backflow. Existence alone says nothing about how much is gained by occupying mode number \(N+1\). How rapidly do those gains vanish?

For a free particle of mass \(m\) in one spatial channel, take a time window of length \(T>0\) centred at the origin. Write \(u=p\sqrt{T/(4m\hbar)}\) for rescaled momentum. The ordinary backflow operator restricted to \(I=(a,b)\), \(0\le a<b<\infty\), acts on \(L^2(I,\dd u)\) by the real symmetric kernel
\begin{equation}
 B(u,v)=-\frac{\sin(u^2-v^2)}{\pi(u-v)}
       =-\frac{u+v}{\pi}\operatorname{sinc}(u^2-v^2),
 \qquad \operatorname{sinc}(x)=\frac{\sin x}{x}.
 \label{eq:kernel}
\end{equation}
We use \(\operatorname{sinc}(0)=1\), so \(B(u,u)=-2u/\pi\). Denote this integral operator by \(B_I\). Its positive eigenvalues are \(\lambda_1^+(B_I)\ge\lambda_2^+(B_I)\ge\cdots>0\). We write \(\lambda_j^-(B_I)=\lambda_j^+(-B_I)\) for the \emph{magnitudes} of its negative eigenvalues. In each list multiplicities are counted separately. All logarithms are natural.

\begin{theorem}\label{thm:main}
Fix \(0\le a<b<\infty\). The compression \(B_I\) is self-adjoint and trace class. For each sign there are infinitely many eigenvalues, and as \(n\to\infty\),
\[
       \log\lambda_n^\pm(B_I)=-2n\log n+O_I(n).
\]
\end{theorem}

For the positive time and frequency limiting operator, Widom's fixed-band prolate asymptotic already has the leading logarithm \(-2n\log n\) \cite[Eq.~(5)]{BK}. It is not the numerical coefficient alone that distinguishes Theorem~\ref{thm:main}. The signed kernel \eqref{eq:kernel} is not a positive concentration kernel. A bound for its sorted singular values would not show that either sign has a \emph{lower} envelope, nor identify the rate at a separately counted index. General estimates on eigenvalue decay for analytic kernels \cite{LR} likewise do not give the two signed lower bounds used here. The corresponding operator on the whole positive half-line is not compact \cite{Penz}. No bounded-band limit below is a claim about successive full-half-line eigenvalues.

The proof has two parts. A joint projection of two time transforms leaves a product of their remainders, each of factorial order. The discarded form has small trace norm and the retained form has at most \(n\) directions of either sign. For the reverse inequality, the Taylor coefficients coupling even powers of one momentum to odd powers of the other contain a diagonally scaled positive moment matrix. We realize this matrix on the physical band itself. Its smallest eigenvalue loses two factorials, but the cost of the moment extraction is only exponential in \(n\). This separation of scales leaves the leading logarithm intact.

\section{The upper estimate: retain one polynomial space}
Put \(w=b-a\), \(d=b^2-a^2\), \(h=\int_a^b u^2\dd u=(b^3-a^3)/3\), and \(c=(a^2+b^2)/2\). Define transforms from \(L^2(I)\) to \(L^2((-1,1),\dd t)\) by
\[
 (Af)(t)=\int_I e^{-it(u^2-c)} f(u)\dd u,\qquad
 (Df)(t)=\int_I u e^{-it(u^2-c)} f(u)\dd u .
\]
Integration in \(t\) gives \(\int_{-1}^1 e^{it(u^2-v^2)}\dd t=2\operatorname{sinc}(u^2-v^2)\), whence
\begin{equation}
 B_I=-\frac{A^*D+D^*A}{2\pi}. \label{eq:factor}
\end{equation}
Both transforms are Hilbert--Schmidt since their squared kernel norms are \(2w\) and \(2h\). Equation \eqref{eq:factor} proves the trace-class assertion.

\begin{proposition}\label{prop:upper}
For each \(n\ge1\) and either sign, with zero padding if needed,
\begin{equation}
 \sum_{j>n}\lambda_j^\pm(B_I)\le
 R_n:=\frac{2\sqrt{wh}}{\pi(2n+1)}\frac{(d/2)^{2n}}{(n!)^2}.
 \label{eq:R}
\end{equation}
\end{proposition}
\begin{proof}
Let \(P_n\) be the orthogonal projection in time onto the polynomials of degree \(<n\), and \(Q_n=1-P_n\). In \eqref{eq:factor} place \(P_n\) between the two transforms to obtain \(F_n\), and \(Q_n\) to obtain \(E_n\). Then \(B_I=F_n+E_n\). In particular \(A^*Q_nD=(Q_n A)^*(Q_nD)\). No retained--discarded cross term survives. The map \(f\mapsto (P_nAf,P_nDf)\) pulls back the form \(-\langle x,y\rangle-\langle y,x\rangle\), up to a positive constant. On two copies of an \(n\)-dimensional space the change of coordinates \(x+y,x-y\) exposes \(n\) positive and \(n\) negative directions. The pullback has at most \(n\) of each.

For real \(s\), the integral Taylor remainder for \(e^{is}\) after degree \(n-1\) is at most \(|s|^n/n!\) in modulus. Projecting a kernel section onto the best time polynomial can only improve on its Taylor polynomial. Since \(|u^2-c|\le d/2\) and \(\int_{-1}^1 |t|^{2n}\dd t=2/(2n+1)\),
\[
 \norm{Q_n A}_{\hs}^2\le\frac{2w(d/2)^{2n}}{(2n+1)(n!)^2},\qquad
 \norm{Q_n D}_{\hs}^2\le\frac{2h(d/2)^{2n}}{(2n+1)(n!)^2}.
\]
The trace norm of a product of two Hilbert--Schmidt operators is bounded by the product of their Hilbert--Schmidt norms. Thus \(\norm{E_n}_1\le R_n\).

For clarity, let \(B=F+E\) with \(\rank F_+\le n\). Exclude the range of \(F_+\) and the first \(j-1\) positive eigenvectors of \(E\) (all of them if fewer). On the orthogonal complement, \(F\) is nonpositive as a quadratic form and the Rayleigh quotient of \(E\) is at most \(\lambda_j^+(E)\). The same upper bound therefore applies to \(B\). The excluded space has dimension at most \(n+j-1\). The min--max principle gives \(\lambda_{n+j}^+(B)\le\lambda_j^+(E)\). Sum over \(j\), and use \(\tr E_+\le\norm{E}_1\). Negating all three operators proves the negative-branch assertion.
\end{proof}

In particular, \(\lambda_{n+1}^\pm(B_I)\le R_n\) and \(\log R_n=-2n\log n+O_I(n)\). A total-rank bound of \(2n\) with no accounting for signs would lose the index that is needed here.

Figure~\ref{fig:tail} returns to the introductory band. Occupying the eight leading positive eigenmodes puts the absolute deficit below \(2.4\times10^{-8}\); the bound does not assert that eight modes are necessary.
\begin{figure}[htbp]
\centering\includegraphics[width=.92\linewidth]{figures/tail.pdf}
\caption{The rigorous upper bound \(R_n\) in \eqref{eq:R} for \(I=(1,2)\). Each dot bounds the sum of the magnitudes left after the first \(n\) modes on \emph{either} branch, counted separately. The dots are values of the bound at integer indices, not computed eigenvalues or measured deficits.}
\label{fig:tail}
\end{figure}

\section{A signed lower estimate from coefficient extraction}
Although the interval \(I\) need not touch the origin, the kernel has an everywhere convergent power series around \((0,0)\):
\begin{equation}
 B(u,v)=-\frac{u+v}{\pi}\sum_{k=0}^{\infty}
 \frac{(-1)^k(u^2-v^2)^{2k}}{(2k+1)!}.
 \label{eq:series}
\end{equation}
Write \(B^{[K]}\) for the integral operator obtained by truncation after \(k=K\). We first identify useful coefficients, then extract them from the \emph{finite} polynomial with tests on \(I\). The full kernel is substituted only after the test norms and the truncation error have both been bounded.

\subsection{A definite block inside an indefinite form}
Choose degrees \(2i\) and \(2j+1\) with \(0\le i,j<n\). Both same-parity blocks vanish; the coefficients of \(u^{2i}v^{2j+1}\) form the cross block.

Only \(v(u^2-v^2)^{2k}\) with \(2k=i+j\) can contribute to this entry. For odd \(i+j\) the entry vanishes; for even \(i+j\) it equals
\[
 -\frac{(-1)^{(i+j)/2+j}}{\pi(2k+1)!}\binom{2k}{i}
 =-\frac{(-1)^{\lfloor i/2\rfloor+\lfloor j/2\rfloor}}{\pi\,i!j!(i+j+1)}.
\]
The two sign exponents have equal parity when \(i,j\) are both even, and also when both are odd. The opposite cross block is its transpose. These coefficients are all present as soon as \(K\ge n-1\).

Define the \(n\times n\) matrices
\[
 D_n=\operatorname{diag}_{0\le i<n}\frac{(-1)^{\lfloor i/2\rfloor}}{i!},
 \qquad H_{ij}=\tfrac12\int_{-1}^1 t^{i+j}\dd t,\qquad S_n=D_nHD_n.
\]
The selected coefficient matrix in even--odd order is
\begin{equation}
 -\frac1\pi\begin{pmatrix}0&S_n\\S_n&0\end{pmatrix}.
 \label{eq:block}
\end{equation}
This is a coefficient matrix, not a compression in an orthonormal basis. Its two signs come from the \emph{same} positive definite matrix. Figure~\ref{fig:block} displays the first nontrivial off-diagonal coupling within that matrix.
\begin{figure}[htbp]
\centering\includegraphics[width=.96\linewidth]{figures/block.pdf}
\caption{The block in \eqref{eq:block} for \(n=3\), multiplied by \(\pi\). Cells show coefficients, not eigenvalues. Pairing even and odd coordinates with opposite or equal signs makes the quadratic form positive or negative, respectively. Realizing these coefficient directions as band-supported functions also requires the norm bound of Lemma~\ref{lem:G}.}
\label{fig:block}
\end{figure}

\begin{lemma}\label{lem:H}
The least eigenvalue of \(S_n\) is at least
\[
 \mu_n=\frac{1}{2n^2 9^n((n-1)!)^2}.
\]
\end{lemma}
\begin{proof}
The Gram matrix \(H\) of \(1,t,\ldots,t^{n-1}\) in \(L^2([-1,1],\dd t/2)\) is positive definite. The normalized Legendre polynomials are \(\sqrt{2j+1}\,P_j(t)\). The sum of the absolute coefficients of \(P_j\) is at most \(3^j\). Indeed \(P_0=1,P_1=t\), and the three-term recurrence bounds the sum at degree \(j+1\) by \(2\cdot3^j+3^{j-1}\le3^{j+1}\). Let \(L\) be the matrix whose rows are the monomial coefficients of the normalized polynomials of degrees \(0,\ldots,n-1\). Then \(LHL^*=1\), so \(H^{-1}=L^*L\). Its trace is bounded by \(\sum_{j<n}(2j+1)9^j\le 2n^2 9^n\). Finally \(\norm{D_n z}\ge\norm z/(n-1)!\), and the assertion follows by applying the least-eigenvalue bound for \(H\) to \(D_nz\).
\end{proof}

\subsection{Moment duals on the physical interval}
A coefficient at the origin is not itself an \(L^2(I)\) test when \(a>0\). To extract it, take \(M=4K+1\), the maximum degree in each variable of the truncated kernel, and form the interval moment matrix
\begin{equation}
 G_{rs}=\int_a^b u^{r+s}\dd u,\qquad
 q_r(u)=\sum_{\ell=0}^M (G^{-1})_{r\ell}u^\ell,\qquad 0\le r,s\le M .
 \label{eq:duals}
\end{equation}
The matrix is positive definite by polynomial independence on \(I\). The functions \(q_r\) are real, \(\int_I q_r(u)u^s\dd u=\delta_{rs}\), and their Gram matrix in \(L^2(I)\) is \(G^{-1}\). Pairing a polynomial kernel of degree at most \(M\) in each variable with \(q_r,q_s\) now extracts its \(u^rv^s\) coefficient exactly.

\begin{lemma}\label{lem:G}
Put \(\beta=3(2+a+b)/w\). Then
\[
 \norm{G^{-1}}\le g_M:=\frac{2(M+1)^2\beta^{2M}}{w}.
\]
\end{lemma}
\begin{proof}
The normalized interval polynomials are \(\sqrt{(2j+1)/w}\,P_j((2u-a-b)/w)\). Under this affine substitution the sum of the absolute coefficients of \(t^\ell\) becomes at most \(((2+a+b)/w)^\ell\). This base exceeds \(1\) since \(a\ge0\). Using the coefficient bound in Lemma~\ref{lem:H}, the row of interval coefficients at degree \(j\) has Euclidean norm at most \(\sqrt{(2j+1)/w}\,\beta^j\). The same inverse-Gram identity shows \(\norm{G^{-1}}\le\tr G^{-1}\le w^{-1}\sum_{j=0}^M(2j+1)\beta^{2j}\le g_M\).
\end{proof}

Fix \(K\ge n-1\), so that all selected degrees through \(2n-1\) lie in \(0,\ldots,M\). For \(z\in\C^n\) define
\[
 f_z^+=\sum_{i=0}^{n-1}z_i(q_{2i}-q_{2i+1}),\qquad
 f_z^-=\sum_{i=0}^{n-1}z_i(q_{2i}+q_{2i+1}).
\]
Each map is injective by the duality in \eqref{eq:duals}. The two combinations correspond to the two signs of the off-diagonal block \eqref{eq:block}. In particular,
\begin{equation}
 \begin{aligned}
 \pm\ip{f_z^\pm}{B^{[K]} f_z^\pm}
 &=\tfrac2\pi\,z^*S_n z\ge \tfrac{2\mu_n}{\pi}\norm z^2, \\
 \norm{f_z^\pm}^2&\le 2g_M\norm z^2 .
 \end{aligned}
 \label{eq:trial}
\end{equation}
Indeed the coefficient vector of \(f_z^\pm\) in the dual family has squared Euclidean norm \(2\norm z^2\), and its physical norm is computed with \(G^{-1}\), not the identity. It is essential to account for this cost before using the test functions in min--max.

\subsection{Choosing the truncation order}
The uniform error of the truncated series follows from \(\operatorname{sinc}x=\int_0^1\cos(tx)\dd t\). The cosine Taylor polynomial through degree \(2K+1\) has the same terms as through degree \(2K\), and its remainder on the real line is bounded by \(|tx|^{2K+2}/(2K+2)!\). Integrating gives a denominator \((2K+3)!\). On \(I\) we have \(u+v\le2b\) and \(|u^2-v^2|\le d\). The Schur bound on the operator therefore gives
\[
 \norm{B_I-B^{[K]}}\le e_K:=\frac{2bw}{\pi}\frac{d^{2K+2}}{(2K+3)!}.
\]
If \(g_M e_K\le\mu_n/(2\pi)\), the perturbation of the quadratic form in \eqref{eq:trial} is at most \(2g_M e_K\norm z^2\le(\mu_n/\pi)\norm z^2\). On dividing by \(\norm{f_z^\pm}^2\) we obtain an \(n\)-dimensional trial space for each sign with
\begin{equation}
 \lambda_n^\pm(B_I)\ \ge\ \frac{\mu_n}{2\pi g_M}. \label{eq:lower}
\end{equation}
For each fixed \(n\) the condition eventually holds as \(K\to\infty\): \(g_{4K+1}\) grows at most exponentially times a polynomial in \(K\), whereas \(e_K\) has a factorial denominator. This already gives both infinite branches.

Existence with an unspecified \(K=K(n)\) would not give a rate: too large a degree makes the physical tests too costly. Take instead \(K=2n\), hence \(M=8n+1\). Substitution into the condition for \eqref{eq:lower} gives the sufficient inequality
\begin{equation}
 \frac{16b\, n^2(M+1)^2 9^n \beta^{2M}d^{4n+2}((n-1)!)^2}
 {(4n+3)!}\le1.
 \label{eq:condition}
\end{equation}
At fixed \(I\) the logarithm of the fraction is \(-2n\log n+O_I(n)\) by Stirling's formula. The fraction consequently tends to zero and \eqref{eq:condition} holds for all sufficiently large \(n\). In \eqref{eq:lower}, \(\log \mu_n=-2n\log n+O(n)\) and \(\log g_{8n+1}=O_I(n)\). This proves the lower logarithmic bound. Proposition~\ref{prop:upper} with \(n-1\) in place of \(n\) yields the matching upper bound, since replacing \(n\) by \(n-1\) changes the term \(n\log n\) by only \(O(\log n)\). This completes the proof of Theorem~\ref{thm:main}.

\section{How many fermionic modes are needed?}
For the backflow measured here, the many-particle observable is a sum of one-body observables. The expected value is therefore \(\tr(\gamma B_I)\) for the one-particle density matrix \(\gamma\) of spin-polarized fermions. It is the expected net change in the number of particles \emph{to the left of the observation point}, not the probability that at least one particle crosses. A Slater determinant occupying \(N\) orthonormal modes has as its density matrix the projection on those modes. More generally \(0\le\gamma\le1\) and \(\tr\gamma=N\).

The \(N\)-particle maximum \(C_I(N)\) is \(\sum_{j=1}^N\lambda_j^+(B_I)\). Indeed, in an eigenbasis of \(B_I\), each diagonal occupation lies in \([0,1]\), and the total occupation is \(N\). Moving weight from a lower eigenvalue to an unfilled higher one cannot decrease the sum; equivalently each occupation beyond the first \(N\) earns at most \(\lambda_N^+\) per unit weight. The largest sum is therefore attained by the Slater determinant on the top \(N\) modes. The limiting capacity is \(C_I=\tr[(B_I)_+]\). Set \(\delta_I(N)=C_I-C_I(N)\).

\begin{corollary}\label{cor:capacity}
For every fixed \(I\) as in Theorem~\ref{thm:main},
\[
 \log\delta_I(N)=-2N\log N+O_I(N).
\]
For absolute error \(\varepsilon>0\), set \(N_I(\varepsilon)=\min\{N\ge0:\delta_I(N)\le\varepsilon\}\). Then
\[
 N_I(\varepsilon)\sim
 \frac{\log(1/\varepsilon)}{2\log\log(1/\varepsilon)}
 \qquad(\varepsilon\downarrow0).
\]
\end{corollary}
\begin{proof}
The first omitted eigenvalue is no larger than the entire positive tail, and Proposition~\ref{prop:upper} bounds that tail from above. Hence
\(\lambda_{N+1}^+(B_I)\le\delta_I(N)\le R_N\); Theorem~\ref{thm:main} and \eqref{eq:R} give the claimed logarithm. The tail decreases strictly to zero. For \(L=\log(1/\varepsilon)\) and any fixed \(0<\eta<1\), evaluate the deficit at the integers immediately below and above \((1-\eta)L/(2\log L)\) and \((1+\eta)L/(2\log L)\), respectively. At either sequence \(N\) we have \(\log N/\log L\to1\) and \(O_I(N)=o(L)\). Thus \(-\log\delta_I(N)=(1-\eta)L+o(L)\) at the lower test point and \((1+\eta)L+o(L)\) at the upper. The two deficits eventually straddle \(\varepsilon\). Let \(\eta\downarrow0\).
\end{proof}

\newpage
\paragraph{What the band law leaves open.}
The constants in \eqref{eq:condition} can make the quantitative lower envelope uninformative at moderate indices, particularly for a narrow interval. No endpoint or width uniformity is implicit in the leading term. The theorem gives neither a coefficient for the \(O_I(n)\) correction nor a ratio of consecutive eigenvalues. A lower Rayleigh bound transports from a band to a larger momentum space by extension of its trial functions by zero. The trace-norm upper bound does not transport in that direction. Consequently the fixed-band law, including its fermion count, does not give an exact unrestricted capacity tail. No conclusion about position localization or the cost of preparing the optimizing Slater states is needed here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed research and validation methods, and oversaw the work. Astra models assisted with mathematical derivations, literature analysis, critique, figure preparation, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization of these quantitative spectral bounds is claimed.

\end{document}